\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,url}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PBD}{\operatorname{PBD}}
\title{Pairwise balanced designs with block sizes five, seven and nine at fifteen exceptional orders}
\author{Christopher Nelson\\
\small Multitude Observatory - Multipass AI LLC\\
\small ORCID 0009-0008-1359-2574}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct index-one pairwise balanced designs with block sizes in $\{5,7,9\}$ for fifteen of the sixteen possible exceptions in Theorem 3.4 of Dukes and Lamken. Eleven designs come from subsets of projective planes of orders eight and sixteen. Four come from translations on one or more layers. Together with the cited theorem, these constructions leave only $43$ undecided among odd orders at least five outside the eleven definite exceptions. We supply explicit blocks and a verifier for all 81,908 pairs.
\end{abstract}

\section{The remaining orders}
A $\PBD(v,K)$ consists of a set of $v$ points and a family of subsets called
blocks, of sizes in $K$, with each pair of distinct points in exactly one
block. Some sizes may be absent. Write $K=\{5,7,9\}$ throughout.

\begin{theorem}\label{main}
A $\PBD(v,K)$ exists for each
\[
v\in\{51,59,71,75,83,87,95,99,107,111,113,115,119,139,179\}.
\]
For $71,75,113$ and $139$, sizes five and seven suffice.
\end{theorem}

Abel and Bennett \cite{ab} reduced the largest unknown order for $K$ to
179. Theorem 3.4 of Dukes and Lamken \cite{dl} gives existence for odd
$v\ge5$ outside eleven definite exceptions
\[
11,13,15,17,19,23,27,29,31,33,39
\]
and sixteen possible exceptions. Removing the orders of Theorem~\ref{main}
from the second list leaves just $43$. This deduction uses their theorem
as stated. We leave $43$ undecided. The constructions in their Lemma 3.5
serve a different purpose. For example, the design there on 75 points
admits blocks of size 15.

\begin{proof}[Proof of Theorem~\ref{main}]
Use the lists in \texttt{anc/pbd579\_all15.json}, indexed by the decimal
representations of the fifteen orders. For each $v$, number the blocks
from zero. For $0\le x<v$ form the integer
\[
R_x=\sum_{j:\,x\in B_j}2^j .
\]
The program \texttt{incidence.py} first checks that each $B_j$ consists
of 5, 7 or 9 distinct integer labels in the stated range. For each $y<x$,
it computes the bitwise intersection of $R_x$ and $R_y$. Its set bits
index precisely the blocks containing both points. In every case it has
one set bit. Table~\ref{counts} gives the block and pair counts.
In particular the four indicated rows have no nines.
\end{proof}

\newpage
\begin{table}[t]
\centering
\begin{tabular}{rlrrrrr}
\toprule
$v$ & Construction & Singletons & Fives & Sevens & Nines & Pairs\\
\midrule
51 & plane over $\mathbb F_8$ & 0 & 33&33&7&1275\\
59 & plane over $\mathbb F_8$ & 0 & 7&49&17&1711\\
71 & \texttt{semi2} & 52 &196&25&0&2485\\
83 & \texttt{lmrh}, transposed &30 &175&53&15&3403\\
87 & plane over $\mathbb F_{16}$ &26&156&73&18&3741\\
95 & plane over $\mathbb F_{16}$ &18&130&89&36&4465\\
99 & plane over $\mathbb F_{16}$ &12&135&69&57&4851\\
107 & plane over $\mathbb F_{16}$ &12&85&101&75&5671\\
111 & plane over $\mathbb F_{16}$ &9&84&81&99&6105\\
115 & plane over $\mathbb F_{16}$ &15&33&125&100&6555\\
119 & plane over $\mathbb F_{16}$ &12&40&89&132&7021\\
\midrule
75 & three layers of 25 & -- &225&25&0&2775\\
113 & one layer of 112 & -- &364&128&0&6328\\
139 & two layers of 69 & -- &621&161&0&9591\\
179 & four layers of 43 & -- &1075&173&43&15931\\
\bottomrule
\end{tabular}
\caption{The fifteen certificates. Singletons count discarded line
intersections. The last column counts pairs checked individually.}
\label{counts}
\end{table}

\section{Restricting planes}
Suppose a subset $S$ of a projective plane meets every line in
$1,5,7$ or $9$ points. Keep the intersections of size at least five.
Each pair in $S$ determines one line, and that line survives. Thus these
intersections form the required design. This use of plane configurations
has precedents in the study of PBD bases \cite{greig}.

One way to find such sets starts with the incidence matrix $M$, with
lines as rows. If $z$ indicates $S$, first impose $Mz=\mathbf1$ over
$\mathbb F_2$. To search for a union of orbits under a group of
collineations, replace each orbit of columns by its sum. Enumerate
solutions to this smaller linear system and check the integer
intersection sizes. A parity test alone would allow a line of size three.
The certificates require only the final sets, stored under
\texttt{points} in \texttt{inputs.json}. Replace selected labels by
their ranks in increasing order, starting at zero.

For $q=8,16$ use binary polynomials modulo $X^3+X+1$ and $X^4+X+1$,
respectively. Bit $i$ encodes the coefficient of $X^i$. Give $(x,y)$
label $qx+y$, the direction of $y=mx+c$ label $q^2+m$, and the vertical
direction label $q^2+q$. Include the line of all directions. For $q=8$
the deleted sets have sizes 22 and 14 and meet every line in zero, two
or four points. Coolsaet, Pagani and Botteldoorn \cite{cpb} classified
the odd and even sets of this plane.

\newpage
For $71$ and $83$ use the tables in Moorhouse's collection \cite{moor},
with both axes numbered from zero. At $71$ intersect the selected labels
with each row of \texttt{semi2}. At $83$ the selected points are
\emph{row indices} of \texttt{lmrh}. For each label collect the selected
rows containing that label. These two procedures use opposite incidence
conventions. The reconstruction checks every pair of rows and every
pair of labels in the original tables.

\section{Developing blocks by translation}
Use the lists under \texttt{seeds} in \texttt{inputs.json}. Each
translation acts simultaneously in every layer and fixes the extra
points. In cyclic layers of size $n$, label $(i,x)$ by $ni+x$, with
$i$ starting at zero and $0\le x<n$. A development takes each indicated
translate once. The explicit check includes all shorter families below.

\paragraph{Order 75.}
Label the points $25i+5a+b$, where $0\le i<3$ and
$a,b\in\Z/5\Z$. Translate all ten seeds by all 25 vectors in
$(\Z/5\Z)^2$, adding the vector to $(a,b)$. One seed is a seven.
To see the size of the search, within each layer a pair determines a
nonzero difference up to sign. Between two layers, put the smaller
layer first and take the directed difference. In either case equal
data, including the layers, mean that one translation takes one pair
to the other. This gives $3\cdot12+3\cdot25=111$ pair orbits, matching
the $21+9\cdot10$ pairs of the seeds.

\paragraph{Order 113.}
Use one layer modulo 112 and extra point 112. The four seeds are
\[
\begin{gathered}
\{0,1,3,9,23,52,88\},\quad \{0,4,21,66,78\},\\
\{0,5,15,73,86\},\quad \{0,7,18,37,77\}.
\end{gathered}
\]
Develop all four fully. The $42+3\cdot20=102$ ordered differences
within the seeds are distinct by subtraction and omit precisely the
nonzero multiples of 16 or 28 among nonzero residues. A pair of covered
difference is a unique translate of its seed pair. Add each coset of
$\langle16\rangle$ once and each coset of $\langle28\rangle$ once,
adjoining 112 only to the latter. The two subgroups intersect in zero,
and the second family also pairs 112 with every residue.

\paragraph{Order 139.}
Develop the eleven seeds modulo 69 in two layers. Add one block for
each residue modulo 23, consisting of the six points of that residue
across both layers and point 138. These 23 sevens supply the pairs
within residue classes and all pairs involving 138.

\paragraph{Order 179.}
Use four layers modulo 43 and the seven extra points 172 through 178.
Include this set of seven as one block. Translate the first three
seeds by all 43 shifts. For each of the other nine, first take its
images under $1,g,g^2$, then translate each image by all 43 shifts.

Here $g$ multiplies the residue by 6 and permutes the layers by
$(0\,1\,2)$, fixing layer 3 as a set. On the extra points it acts by
$(172\,173\,174)(175\,176\,177)$, fixing 178. Since $6^3\equiv1\pmod{43}$,
$g$ has order three. It preserves each of the first three seeds as a set.
The total number of blocks is $1+3\cdot43+9\cdot129=1291$.

\newpage
\section{Reproducing the computation}
From \texttt{anc}, using Python 3.10 or later with its standard library, run
\begin{verbatim}
python -I -S incidence.py
\end{verbatim}
The five columns are the order, the three block counts in increasing
order of size, and the number of pairs. The last line reads
\begin{verbatim}
PASS 15 designs, 5232 blocks, 81908 pairs
\end{verbatim}
For an optional comparison with the construction data, run
\texttt{python -I -S rebuild.py}. This reconstructs thirteen designs and
prints \texttt{MATCH 13 designs}. To include the other two, save the
numerical files \texttt{planes/semi2} and \texttt{planes/lmrh} from
\cite{moor} under their respective base names. Run
\begin{verbatim}
python -I -S rebuild.py semi2 lmrh
\end{verbatim}
This prints the singleton counts and ends with \texttt{MATCH 15 designs}.
The comparison ignores the ordering of blocks and of entries within
blocks, retaining multiplicities.

The result concerns existence. We make no assertion about uniqueness,
enumeration or resolvability. Our contribution is an explicit set of
witnesses for the printed list. The literature search may have missed
earlier examples, particularly in unindexed or paywalled work. We claim
no priority for the sets or designs.

\paragraph{How the work was made.}
GPT found thirteen designs and Gemini found two. Gemini and Claude checked the GPT designs. GPT checked both Gemini designs, verified Claude's compilation and wrote the paper. These are model checks. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics.

\end{document}